\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.2in]{geometry}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{.7\linespacing\@plus.3\linespacing}%
  {.5\linespacing}{\normalfont\bfseries}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\theoremstyle{definition}

\newtheorem{construction}[theorem]{Construction}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\eps}{\varepsilon}
\newcommand{\vp}{\varpi}
\newcommand{\Nm}{\mathrm{Nm}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Ind}{\mathrm{Ind}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Ver}{\mathrm{Ver}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\GL}{\mathrm{GL}}

\begin{document}

\title{Depth-bounded converse theorems fail up to rank $n-2$}

\author{William Johnson}
\thanks{The author is currently enrolled as a non-degree student at the University of Maryland, College Park. This research was conducted independently.}
\email{wlj1@umd.edu}
\date{December 2026}
\subjclass[2020]{Primary 11S37; Secondary 11F70, 22E50}
\keywords{Local converse theorem, epsilon factors, Weil group, depth, supercuspidal representations}

\begin{abstract}
Luo and Stevens conjecture that, for $F$ a non-Archimedean local field, a supercuspidal representation of
$\GL_n(F)$ is determined by its central character and its twisted gamma factors against the supercuspidal
representations of $\GL_r(F)$ with $r\le\lfloor n/2\rfloor$ of at most equal depth.  This is now known to fail
for every $n\ge3$.  Working with representations of the Weil group, we show that it fails even with twists of
rank up to $n-2$: if the residue characteristic of $F$ exceeds $n$ and $F$ contains the $n$-th roots of unity,
then for every $n\ge3$ and every integer $M\ge1$ there are two non-isomorphic, twist-minimal, irreducible
$n$-dimensional representations of depth $M-1/n$ with the same determinant and the same epsilon factors against
all irreducible twists of dimension at most $n-2$ and depth less than $M$.  The main results are formalized in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The conjecture}
Let $F$ be a non-Archimedean local field, with ring of integers $\cO_F$, maximal ideal $\fp_F$, and residue
field of characteristic $p$.  Supercuspidal representations of $\GL_n(F)$ with the same central character are
determined by their twisted gamma factors against the representations of $\GL_r(F)$ with $r\le n-1$
\cite{Henniart1993}, and even with $r\le n-2$ \cite{Chen2006,CogdellPS1999,HakimOffen2015}.  As conjectured by
Jacquet \cite{JiangNienStevens2015} and proved by Jacquet and Liu \cite{JacquetLiu2018} and by Chai
\cite{Chai2019} (see also \cite{ALSX2016,YanZhang2026}), the range $r\le\lfloor n/2\rfloor$ suffices, and this
bound cannot be lowered in general \cite{ALST2018,Adrian2023}; Henniart gave examples of the same kind for $L$-
and $\eps$-factors, built from representations of the Weil group \cite{Henniart1990}.  Luo and Stevens asked whether one may moreover restrict the depth of the twisting
representations \cite{LuoStevens2025}:

\begin{quote}
\textbf{Conjecture} (Luo--Stevens).  \emph{Let $\pi_1$ and $\pi_2$ be irreducible supercuspidal
representations of $\GL_n(F)$ with the same central character.  If
$\gamma(s,\pi_1\times\tau,\psi_F)=\gamma(s,\pi_2\times\tau,\psi_F)$ for all irreducible supercuspidal
representations $\tau$ of $\GL_r(F)$ with $1\le r\le\lfloor n/2\rfloor$ and $d(\tau)\le d(\pi_i)$, then
$\pi_1\cong\pi_2$.}
\end{quote}

Here $\psi_F$ is trivial on $\fp_F$ and not on $\cO_F$, and $d(\pi)$ is the Moy--Prasad depth: $d(\pi)=m/e(F[\beta]|F)$
if $\pi$ contains a simple type attached to a simple stratum $[\mathfrak A,m,0,\beta]$ \cite{LuoStevens2025}.
Luo and Stevens note that the analogue with $d(\tau)\le2d(\pi_i)$ follows from the work of Deligne and Henniart
\cite{DeligneHenniart1981}, and that the conjecture holds for depth-zero representations and for simple supercuspidal
representations \cite{AdrianLiu2016,BushnellHenniart2014b,Xu2013}.  They prove it for the ``middle''
supercuspidal representations of depth $1/N$ of $\GL(2N,F)$, and Adrian, Horzepa, and Luo prove a converse theorem
with twists of bounded rank and depth for the $k$-middle supercuspidal representations of $\GL(kN,F)$
\cite{AdrianHorzepaLuo2026}.  At depth zero, Nien and Zhang prove converse theorems with twists by characters of
depth zero for small $n$ \cite{NienZhang2021}.

Koide has recently answered the main questions about the conjecture \cite{Koide2026}.  It fails for every
$n\ge3$ over every non-Archimedean local field; it holds for $n=2$ and at every depth of the form $1/e$; the
factor $2$ above can be replaced by $3/2$, and by no smaller constant uniformly in $F$, $n$, and the depth; and
for odd $n=2e+1$ and $q_F>2$ it fails at depth $2/n$, the only separating twists of rank at most $e$ being those of rank $e$
and depth $1/e$.  The present paper was written independently of \cite{Koide2026}, and several of its results
overlap with those of Koide.  Our proofs are different: they take place entirely on the Galois side, and every
result is formalized in Lean (\S\ref{ss:lean}).  After each result we say what is new.

\subsection{The Galois side}
Let $W_F$ be the Weil group of $F$.  All representations of $W_F$ are continuous, complex, and
finite-dimensional.  The depth of a representation $\rho$ of $W_F$ is
$d(\rho)=\inf\{r\ge0:\rho(G_F^v)=1\text{ for all }v>r\}$, where $G_F^v$ is the upper ramification
filtration (\S\ref{ss:depth}).  We fix a non-trivial additive character $\psi$ of $F$ and write
$\eps(s,\rho,\psi)$ for the local constant of Langlands and Deligne.  On the Galois side the conjecture in
dimension $n$ reads:

\begin{quote}
\emph{Let $\sigma,\sigma'$ be irreducible $n$-dimensional representations of $W_F$ with
$\det\sigma=\det\sigma'$.  If $\eps(s,\sigma\otimes\tau,\psi)=\eps(s,\sigma'\otimes\tau,\psi)$ for every
irreducible representation $\tau$ of $W_F$ with $\dim\tau\le\lfloor n/2\rfloor$ and $d(\tau)\le d(\sigma)$,
then $\sigma\cong\sigma'$.}
\end{quote}

This statement does not depend on $\psi$, and by the local Langlands correspondence it is equivalent to the
Luo--Stevens conjecture for $\GL_n(F)$ (Proposition~\ref{prop:llc}); we call it the Luo--Stevens conjecture in
dimension $n$.  All our proofs take place on the Galois side.  (For a converse theorem formulated directly for
representations of the Weil group, with twists of dimension at most $n$, see \cite[\S2]{Heiermann1996}.)

\subsection{Results}
Our main result concerns the dimension of the twists.

\begin{maintheorem}\label{thmRank}
Let $n\ge3$ and $M\ge1$ be integers, and let $F$ be a non-Archimedean local field, of any characteristic,
whose residue characteristic $p$ satisfies $p>n$ and which contains the $n$-th roots of unity.  There exist
irreducible $n$-dimensional representations $R\not\cong R'$ of $W_F$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\det R=\det R'$, and $d(R)=d(R')=M-1/n$;
\item $R$ and $R'$ are twist-minimal: $d(R\otimes\chi)\ge d(R)$ and $d(R'\otimes\chi)\ge d(R')$ for every
character $\chi$ of $F^\times$;
\item $\eps(s,R\otimes\tau,\psi)=\eps(s,R'\otimes\tau,\psi)$ for every irreducible representation $\tau$
of $W_F$ with $\dim\tau\le n-2$ and $d(\tau)<M$;
\item there is a character $\chi$ of $F^\times$ of depth $M$ with $\eps(\tfrac12,R\otimes\chi,\psi)\ne
\eps(\tfrac12,R'\otimes\chi,\psi)$.
\end{enumerate}
\end{maintheorem}

Since $\lfloor n/2\rfloor\le n-2$ and $M-1/n<M$, the pair $(R,R')$ violates the Luo--Stevens conjecture in
dimension $n$, and the conjecture is not rescued by enlarging at the same time its rank range to $n-2$ and its
depth range to $d(\tau)<\lceil d(\sigma)\rceil$.  By (iv), a character of depth $M$ separates the pair.

The pair consists of two members of Koide's family \cite{Koide2026}, up to normalization (for $M=1$, of the case
$d=1$ of his construction, which his proof covers once $n\ge4$).  For $n\in\{3,4\}$, where $n-2=\lfloor n/2\rfloor$,
Theorem~\ref{thmRank} therefore follows from his work.  What is new is the agreement against the twists of
dimension $k$ with $\lfloor n/2\rfloor<k\le n-2$ for $n\ge5$.  Koide's argument uses that a twist of rank
$h\le\lfloor n/2\rfloor$ and depth less than $M$ has depth at most $M-2/n$, which fails for $h>n/2$; a valuation
estimate for a norm polynomial (Lemma~\ref{lem:normpoly}) replaces it.

\begin{maincorollary}\label{corMult}
Let $n\ge3$, let $F$ be as in Theorem~\ref{thmRank}, and let $C<n/(n-1)$.  There are non-isomorphic irreducible
$n$-dimensional representations $\sigma,\sigma'$ of $W_F$ with equal determinants and equal epsilon factors
against every irreducible $\tau$ with $\dim\tau\le\lfloor n/2\rfloor$ and $d(\tau)\le C\,d(\sigma)$.  When
$n$ is odd this holds with $d(\sigma)=2/n$, and for every $n$ with $d(\sigma)=1-1/n$.
\end{maincorollary}

By \cite{Koide2026}, $d(\tau)\le\frac32d(\sigma)$ always suffices, so for $n=3$ the constant in
Corollary~\ref{corMult} is optimal.  For odd $n$ the bound $n/(n-1)$ also follows from \cite{Koide2026} when $q_F>2$; for even
$n\ge4$ it is not stated there, although his proof also covers the case of depth $1-1/n$ when $p\nmid n$.  Our pairs give no larger lower bound
(Corollary~\ref{cor:sharpD}).

Koide shows that the conjecture holds in dimension two \cite{Koide2026}.  The next result shows that its depth
bound is then optimal: it can be lowered neither by a constant factor nor, at a fixed depth, by one step.

\begin{maintheorem}\label{thmSharp}
Let $p$ be odd.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $M\ge2$ and $D=M-\frac12$.  There are irreducible two-dimensional representations $R\not\cong R'$ of
$W_F$ with $\det R=\det R'$ and $d(R)=d(R')=D$, such that $\eps(s,R\otimes\chi,\psi)=\eps(s,R'\otimes\chi,\psi)$
for every character $\chi$ with $d(\chi)\le D-1$, and $\eps(\frac12,R\otimes\chi,\psi)\ne
\eps(\frac12,R'\otimes\chi,\psi)$ for some character $\chi$ of depth $M-1$.
\item Let $C<1$.  Then the Luo--Stevens conjecture in dimension two fails with $d(\tau)\le d(\sigma)$ replaced
by $d(\tau)\le C\,d(\sigma)$.
\end{enumerate}
\end{maintheorem}

As depths of characters are integers, $d(\chi)\le D-1$ means $d(\chi)\le M-2$: the depth ceiling cannot be
lowered by one, and $\lfloor D\rfloor=M-1$ is the exact threshold for these pairs.

Finally, let $n=2k+1\ge3$ be odd and $F$ as in Theorem~\ref{thmRank}.  For $b$ in the residue field $k_F$ let
$R_b$ be the representation of depth $2/n$ of Section~\ref{ss:C}.  For $b\ne0$, $R_b$ and $R_{-b}$ are
non-isomorphic, with equal determinants and equal epsilon factors against every representation of $W_F$ of depth
zero (Proposition~\ref{prop:Cbasic}).  Koide shows that among the twists of dimension at most $k$, only those of
dimension $k$ and depth $1/k$ separate such pairs \cite{Koide2026}.  The next result identifies these separating
twists explicitly over $F$ and computes the quotient of epsilon factors.

\begin{maintheorem}\label{thmSep}
Let $n=2k+1\ge3$, $F$ as in Theorem~\ref{thmRank}, and $b\in k_F^\times$.  For every tame totally ramified
extension $K/F$ of degree $k$, Proposition~\ref{prop:sepC} gives explicitly the quotient
$\eps(\frac12,R_b\otimes\tau,\psi)/\eps(\frac12,R_{-b}\otimes\tau,\psi)$ for every irreducible
$\tau=\Ind_{K/F}\chi$ with $\chi$ of depth one; these $\tau$ have dimension $k$ and depth $2/(n-1)$, and some of
them separate $R_b$ from $R_{-b}$.  The least depth of an irreducible $\tau$ with $\dim\tau\le k$ separating $R_b$
from $R_{-b}$ is $2/(n-1)$; it is attained by such a $\tau$ of dimension $k$, and by no such $\tau$ with
$\dim\tau<k$.
\end{maintheorem}

For $n=3$ the separating characters and the quotient are in \cite{Koide2026}, by essentially our computation; for
$n\ge5$ his proof passes through local Fourier transforms over $k((t))$ and a transfer to mixed characteristic,
while ours stays over $F$.

\subsection{Formalization}\label{ss:lean}
Our results on representations of the Weil group, namely Theorems~\ref{thmRank}, \ref{thmSharp},
and~\ref{thmSep}, Corollary~\ref{corMult}, and the results of Sections~\ref{sec:B}--\ref{sec:consequences}, are
formalized in Lean~4 with Mathlib in the repository
\url{https://github.com/wlpjohnson-math/weil-converse-lean}.  The theorems are in the folder
\texttt{WeilConverse/DepthBounded} (the main results in \texttt{Representations.lean}), which builds on
\texttt{WeilConverse/Shared} and on the repository
\url{https://github.com/wlpjohnson-math/local-constants-lean}; the file \texttt{docs/PaperCorrespondence.md}
gives the Lean name of every result of this paper, and \texttt{WeilConverse/Spec.lean} records the statements.
The formalization takes as explicit hypotheses
the standard inputs on the Galois side that Mathlib does not yet provide: the Weil group and its ramification
filtration, local class field theory, the Artin conductor, and the local constants of Langlands and Deligne; it
uses no further axioms.  The consequences for $\GL_n(F)$ then follow from the local Langlands correspondence
(Proposition~\ref{prop:llc}), which is not part of the formalization.

\subsection{The method}
Let $E=F(t)$ with $t^n=\vp$, let $\xi$ be a character of $E^\times$ with leading element $c=t^{-W}$, $W=nM-1$,
so that $R=\Ind_{E/F}\xi$ has depth $M-1/n$, and let $R'=\Ind_{E/F}(\xi\mu)$ with $\mu$ of conductor $2$, trivial
on $F^\times$ and on $t$.  By Deligne's formula, a twist by $\tau=\Ind_{K/F}\chi$ changes the quotient of
epsilon factors by $\mu(P(c))^{-1}$, where $P(X)=\Nm_{K/F}(X+b)\in F[X]$ and $b$ is a leading element of
$\chi$.  If $d(\tau)<M$, the integrality of valuations in $F$ forces the norm into $c^kU_E^{n-k}$
(Lemma~\ref{lem:normpoly}), and $\mu$ cannot see it when $k\le n-2$; a character of depth $M$ moves the leading
element to $t^{-nM}(1+t)$, and $\mu(1+t)\ne1$.  This adapts the method used for the sharpness of the bound
$\lfloor n/2\rfloor$ \cite{ALST2018,Adrian2023,AdrianStevens2026}, which rests on Moy's formula for the epsilon
factors of admissible characters \cite{Moy1986}: there too the comparison reduces to evaluating a character at
the characteristic polynomial of the twisting element, and valuation estimates for it decide which twists see the
difference.  Lemma~\ref{lem:normpoly} is our version of these estimates, valid for all twists of dimension less
than $n$ and depth less than $\lceil d(R)\rceil$; we use it against a bound on the depth rather than on the rank,
so that it controls the twists of every dimension up to $n-2$ at once, including those induced from fields not
linearly disjoint from $E$.

\subsection{Questions}
Let $C_n(F)$ be the infimum of the constants $C$ such that the Luo--Stevens conjecture in dimension $n$ holds
with $d(\tau)\le C\,d(\sigma)$.  Then $C_2(F)=1$ for odd $p$ (\cite{Koide2026} and Theorem~\ref{thmSharp}),
and $C_3(F)=3/2$, or $6/5$ if $q_F=2$ \cite{Koide2026}.  For $n\ge4$, $p>n$, and $\mu_n\subset F$ we have
$n/(n-1)\le C_n(F)\le3/2$ (Corollary~\ref{corMult} and \cite{Koide2026}), and our constructions give no better lower bound
(Corollary~\ref{cor:sharpD}).
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Is $C_n(F)=n/(n-1)$?
\item Does the conjecture hold with $\lfloor n/2\rfloor$ replaced by $n-1$, keeping $d(\tau)\le d(\sigma)$
(Question~\ref{q:nminus1})?  By Theorem~\ref{thmRank}, $n-1$ could not then be lowered to $n-2$.
\end{enumerate}

\section{Preliminaries}\label{sec:prelim}

\subsection{Local fields}\label{ss:fields}
All extensions of $F$ lie in a fixed separable closure $\overline{F}$, and $v_F$ also denotes the unique
extension of the normalized valuation of $F$ to $\overline{F}$.  For a non-Archimedean local field $K$ we use the
standard notation $\cO_K$, $\fp_K$, $k_K$, $q_K=|k_K|$, and $v_K$, and we put $U_K^0=U_K=\cO_K^\times$ and
$U_K^m=1+\fp_K^m$ for $m\ge1$.  For a finite separable extension $L/K$ we write $e(L/K)$, $f(L/K)$, $\Nm_{L/K}$,
$\Tr_{L/K}$, and $d_{L/K}$ for the ramification index, the residue degree, the norm, the trace, and the exponent
of the different; $L/K$ is tame if $p\nmid e(L/K)$.  The group $\mu_{q_K-1}(K)$ of roots of unity of order
prime to $p$ maps isomorphically onto $k_K^\times$, and $U_K=\mu_{q_K-1}(K)\times U_K^1$.

\begin{lemma}\label{lem:tracenorm}
Let $L/K$ be a finite tame extension and $e=e(L/K)$.  Then $\Tr_{L/K}(\fp_L^m)=\fp_K^{\lceil m/e\rceil}$ for every
$m\in\Z$.  If $m\ge1$, then
\begin{equation}\label{eq:tracenorm}
\Nm_{L/K}(1+x)\in(1+\Tr_{L/K}x)\,U_K^{\lceil2m/e\rceil}\quad(x\in\fp_L^m),\qquad
\Nm_{L/K}(U_L^m)\subset U_K^{\lceil m/e\rceil}.
\end{equation}
\end{lemma}
\begin{proof}
As $L/K$ is tame, $d_{L/K}=e-1$, so $\Tr_{L/K}(\fp_L^m)=\fp_K^{\lfloor(m+e-1)/e\rfloor}=\fp_K^{\lceil m/e\rceil}$
\cite{SerreLocalFields1979}.  Let $x\in\fp_L^m$, and let $x_1,\dots,x_r$, $r=[L:K]$, be the images of $x$
under the $K$-embeddings of $L$ into a Galois closure (with multiplicity).  The elementary symmetric function
$s_j$ of degree $j$ in the $x_i$ lies in $K$ and has $v_K\ge jm/e$, so it lies in $\fp_K^{\lceil jm/e\rceil}$.
Since $\Nm_{L/K}(1+x)=1+\sum_{j\ge1}s_j$, $s_1=\Tr_{L/K}x$, and $1+\Tr_{L/K}x\in U_K^{\lceil m/e\rceil}$, both
assertions follow.
\end{proof}

\subsection{Depth}\label{ss:depth}
We use the upper numbering filtration $(G_F^v)_{v\ge0}$ of the absolute Galois group $G_F$; $I_F=G_F^0$ is the
inertia group, and the closure $P_F$ of $\bigcup_{v>0}G_F^v$ is the wild inertia group, a pro-$p$ group with
$I_F/P_F$ pro-cyclic.  The Weil group $W_F\subset G_F$ contains $I_F$, with $W_F/I_F\cong\Z$, and for a finite
extension $K/F$ the group $W_K$ is open of index $[K:F]$ in $W_F$; every open subgroup of finite index of $W_F$ is
of this form.  By local class field theory we identify characters of $K^\times$ with characters of $W_K$.  We use
the following classical facts \cite{SerreLocalFields1979,Tate1979}.

\begin{proposition}\label{prop:cft}
Let $L/K$ be a finite separable extension of finite extensions of $F$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{C:norm} For a character $\chi$ of $K^\times$, the restriction of $\chi$ to $W_L$ is
$\chi_L:=\chi\circ\Nm_{L/K}$.
\item\label{C:ver} For a character $\theta$ of $L^\times$, the character $\theta|_{K^\times}$ corresponds to
$\theta\circ\Ver$, where $\Ver:W_K^{\mathrm{ab}}\to W_L^{\mathrm{ab}}$ is the transfer.
\item\label{C:conj} For $s\in W_K$ and a character $\theta$ of $L^\times$, the character $h\mapsto\theta(s^{-1}hs)$
of $W_{s(L)}=sW_Ls^{-1}$ corresponds to $\theta\circ s^{-1}$.
\item\label{C:upper} For every integer $m\ge0$, the image of $U_K^m$ in $W_K^{\mathrm{ab}}$ is that of $G_K^m$,
and the image of $G_K^v$ is that of $G_K^{\lceil v\rceil}$ for every real $v\ge0$.
\end{enumerate}
\end{proposition}

The \emph{conductor exponent} $a(\chi)$ of a character is the least $a\ge0$ with $\chi(U_K^a)=1$.  For a
representation $\rho$ of $W_F$ on $V$ the Artin conductor and the depth are
\[a(\rho)=\dim\bigl(V/V^{I_F}\bigr)+\int_0^\infty\dim\bigl(V/V^{G_F^v}\bigr)\,dv,\qquad
d(\rho)=\inf\{r\ge0:\ \rho(G_F^v)=1\ \text{for all }v>r\}.\]
Every irreducible representation of $W_F$ is the twist of one with finite image by an unramified character
\cite{Tate1979}, so $\rho(I_F)$ is finite and Artin's theory applies \cite{SerreLocalFields1979}: $a(\rho)$ is a
non-negative integer, additive in $\rho$, equal to $a(\chi)$ for a character, and for a finite separable
$K/F$ and a representation $\rho$ of $W_K$,
\begin{equation}\label{eq:condind}
a(\Ind_{K/F}\rho)=f(K/F)\bigl(a(\rho)+d_{K/F}\dim\rho\bigr).
\end{equation}
By Proposition~\ref{C:upper}, $d(\chi)=\max(a(\chi)-1,0)$ is an integer.  For all representations,
$d(\rho\otimes\rho')\le\max(d(\rho),d(\rho'))$, and the depth of a subrepresentation is at most the depth of
the whole.

\begin{lemma}\label{lem:depth}
Let $\rho$ be an irreducible representation of $W_F$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{D:cond} If $\rho$ is not an unramified character, then $a(\rho)=\dim\rho\cdot(1+d(\rho))$.
\item\label{D:twist} If $\chi$ is a character with $d(\chi)\ne d(\rho)$, then
$d(\rho\otimes\chi)=\max(d(\rho),d(\chi))$.
\item\label{D:res} If $K/F$ is finite and tame, with $e=e(K/F)$, then $P_K=P_F$ and $G_K^{ev}=G_F^v$ for every
$v>0$; hence $d(\rho|_{W_K})=e\,d(\rho)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (i) is \cite[Lemma~2.3]{ABPS2016} (see also \cite{BushnellHenniart2017}): each $V^{G_F^v}$ is a
subrepresentation, so it is $V$ if $v>d(\rho)$ and $0$ if $v<d(\rho)$, and likewise $V^{I_F}=0$.  For (ii), let
$r_1<r_2$ be the two depths.  For $r_1<v<r_2$ exactly one of $\rho$ and $\chi$ is trivial on $G_F^v$, so
$\rho\otimes\chi$ is not; for $v>r_2$ both are.  The first assertion of (iii) is
\cite[1.2, Lemma~1]{BushnellHenniart2017}, and the formula for the depth follows.
\end{proof}

\begin{lemma}\label{lem:inddepth}
Let $K/F$ be a finite tame extension with $e=e(K/F)$, and $\rho$ a representation of $W_K$.  Then
$d(\Ind_{K/F}\rho)=d(\rho)/e$.
\end{lemma}
\begin{proof}
Let $v>0$.  The group $N=G_F^v=G_K^{ev}$ is contained in $P_F\subset W_K$ and is normal in $W_F$.  If
$\Ind_{K/F}\rho$ is trivial on $N$, so is $\rho$, which is a quotient of the restriction of
$\Ind_{K/F}\rho$ to $W_K$ (Frobenius reciprocity).  Conversely, if $\rho$ is trivial on $N$, then on the space
of functions $f:W_F\to V_\rho$ with $f(hx)=\rho(h)f(x)$, an element $y\in N$ acts by
$f\mapsto(x\mapsto f(xy))=(x\mapsto\rho(xyx^{-1})f(x))$, which is trivial because $xyx^{-1}\in N$.  Thus
$\Ind_{K/F}\rho$ is trivial on $G_F^v$ if and only if $\rho$ is trivial on $G_K^{ev}$.
\end{proof}

\begin{lemma}[tame probes]\label{lem:probes}
Let $\tau$ be an irreducible representation of $W_F$ of dimension $k$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $k<p$, then $\tau\cong\Ind_{K/F}\chi$ for a tame extension $K/F$ of degree $k$ and a character $\chi$
of $K^\times$; then $d(\tau)=d(\chi)/e(K/F)$.
\item If $d(\tau)=0$, then $\tau\cong\Ind_{K/F}\chi$ for the unramified extension $K/F$ of degree $k$ and a
character $\chi$ of $K^\times$ with $a(\chi)\le1$.
\item If $d(\tau)>0$, then $d(\tau)\ge1/k$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (i) and (ii) are special cases of the classification of the irreducible representations of $W_F$
\cite{BushnellHenniart2014,Moy1986}; we include the short argument.

(iii) If $k=1$ the depth is an integer.  If $k\ge2$, then $a(\tau)=k(1+d(\tau))$ is an integer by
Lemma~\ref{D:cond}, so $k\,d(\tau)\in\Z$.

(i) and (ii).  As $\tau(I_F)$ is finite, $N_0=\ker\tau\cap I_F$ is open in $W_F$, so every subgroup containing
$N_0$ is open.  We use Clifford's theorem \cite{SerreLinearReps1977}, whose proof applies verbatim: if $N$ is
normal in $G$, $G$ acts irreducibly on $V$, and $V|_N$ is a finite sum of isotypic components, then the
stabilizer $H$ of one of them, $V_1$, has finite index, $V_1$ is irreducible under $H$, and
$V\cong\Ind_H^GV_1$.  First apply this to $N=P_F$, whose image is a finite $p$-group: an isotypic component
$V_\alpha$ has type $\alpha$ of dimension a power of $p$ dividing $k$, so $\dim\alpha=1$ in case (i); in case
(ii) $\tau$ is trivial on $P_F$, $\alpha=1$, and the stabilizer $H_1$ is $W_F$.  So $P_F$ acts on $V_\alpha$ by
scalars.  As $I_F/P_F$ is pro-cyclic, the image of $H_1\cap I_F$ in $GL(V_\alpha)$ is a finite abelian group;
applying Clifford's theorem to $H_1\cap I_F\subset H_1$ gives a subgroup $H_2\supset H_1\cap I_F\supset P_F$ of
finite index and an irreducible representation $V_\beta$ of $H_2$ on which $H_2\cap I_F=H_1\cap I_F$ acts by
scalars, with $\tau\cong\Ind_{H_1}^{W_F}V_\alpha\cong\Ind_{H_2}^{W_F}V_\beta$ by transitivity of induction.
Since $N_0$ acts trivially, $N_0\subset H_1\cap I_F\subset H_2$, so $H_2$ is open.  An element $\Phi\in H_2$
mapping to a generator of the group $H_2/(H_2\cap I_F)\subset W_F/I_F\cong\Z$, which is non-trivial as
$[W_F:H_2]$ is finite, has an eigenvector, which spans an $H_2$-stable line; so $V_\beta$ is a character $\chi$ of
$H_2$.  Then $H_2$ is open of index $k$, so $H_2=W_K$ with $[K:F]=k$, and $K/F$ is tame as $P_F\subset W_K$.  In
case (ii), $H_2\supset I_F$, so $K/F$ is unramified, and $\chi$ is trivial on $P_F=P_K$, hence on $G_K^v$ for
every $v>0$, so $a(\chi)\le1$ by Proposition~\ref{C:upper}.  The depth formula in (i) is
Lemma~\ref{lem:inddepth}.
\end{proof}

\subsection{Local constants and leading elements}\label{ss:eps}
We use the local constants $\eps(s,\rho,\psi_K)$ of Langlands and Deligne, defined for a finite separable
extension $K/F$, a non-trivial additive character $\psi_K$ of $K$, and a representation $\rho$ of $W_K$
\cite{Deligne1973,Tate1979}.  The \emph{level} of $\psi_K$ is the integer $\ell$ such that $\psi_K$ is trivial on
$\fp_K^\ell$ and not on $\fp_K^{\ell-1}$.  We use the following standard properties
\cite{Tate1979,Deligne1973,BushnellHenniart2006}.

\begin{proposition}\label{prop:eps}
Let $K/F$ be a finite separable extension, $\psi_K$ a non-trivial additive character of $K$, and $\rho,\rho'$
representations of $W_K$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{E:add} \emph{Additivity:} $\eps(s,\rho\oplus\rho',\psi_K)=\eps(s,\rho,\psi_K)\,\eps(s,\rho',\psi_K)$.
\item\label{E:tate} \emph{Tate's formula:} if $\psi_K$ has level $\ell$ and $\theta$ is a character of
$K^\times$ with $a=a(\theta)\ge1$, then for every $c\in K$ with $v_K(c)=\ell-a$,
$\eps(\tfrac12,\theta,\psi_K)=q_K^{-a/2}\sum_{u\in U_K/U_K^a}\theta^{-1}(cu)\,\psi_K(cu)$.
\item\label{E:s} \emph{Dependence on $s$:} if $\psi_K$ has level one, then
$\eps(s,\rho,\psi_K)=\eps(\tfrac12,\rho,\psi_K)\,q_K^{(a(\rho)-\dim\rho)(\frac12-s)}$.
\item\label{E:psi} \emph{Change of additive character:} for $\beta\in K^\times$, let
$\psi_K^\beta(x)=\psi_K(\beta x)$; then
$\eps(s,\rho,\psi_K^\beta)=\det\rho(\beta)\,|\beta|_K^{\dim\rho\,(s-\frac12)}\,\eps(s,\rho,\psi_K)$.
\item\label{E:ind} \emph{Induction:} for a finite separable extension $L/K$ and $\psi_L=\psi_K\circ\Tr_{L/K}$, there
is a constant $\lambda^{\mathrm{ind}}_{L/K}=\lambda^{\mathrm{ind}}_{L/K}(\psi_K)$ such that
$\eps(s,\Ind_{L/K}\rho,\psi_K)=(\lambda^{\mathrm{ind}}_{L/K})^{\dim\rho}\,\eps(s,\rho,\psi_L)$ for every
representation $\rho$ of $W_L$ and every $s\in\C$.
\end{enumerate}
\end{proposition}

From now on $\psi$ is an additive character of $F$ of level one; this is the normalization of
\cite{LuoStevens2025}.  For a finite separable extension $K/F$ we put $\psi_K=\psi\circ\Tr_{K/F}$ and
$\eps_K(\rho)=\eps(\frac12,\rho,\psi_K)$.  If $K/F$ is tame, $\psi_K$ has level one by Lemma~\ref{lem:tracenorm},
so by Proposition~\ref{E:s}, for $K/F$ tame,
\begin{equation}\label{eq:sdep}
\eps(s,\rho,\psi_K)=\eps_K(\rho)\,q_K^{(a(\rho)-\dim\rho)(\frac12-s)},
\end{equation}
and two representations of the same dimension have the same epsilon function if and only if they have the
same conductor and the same value at $s=\frac12$.  For $F\subset K\subset L$ we have
$\psi_L=\psi_K\circ\Tr_{L/K}$, so Proposition~\ref{E:ind} applies to these characters.  We write $\lambda$ for
the non-trivial character $\bar x\mapsto\psi(x)$ ($x\in\cO_F$) of $k_F$.

Let $K/F$ be tame and $\theta$ a character of $K^\times$ with $a=a(\theta)\ge2$.  A \emph{leading element} of
$\theta$ is an element $c\in K$ with $\theta(1+x)=\psi_K(cx)$ for all $x\in\fp_K^{\lceil a/2\rceil}$.  As $x\mapsto
\theta(1+x)$ is a character of $\fp_K^{\lceil a/2\rceil}/\fp_K^a$, non-trivial on $\fp_K^{a-1}$, and $\psi_K$
has level one, leading elements exist, have valuation $1-a=-d(\theta)$, and form one coset
$c\,U_K^{\lfloor a/2\rfloor}$; conversely, for every $c$ with $v_K(c)=1-a$ the map $1+x\mapsto\psi_K(cx)$ is a
character of $U_K^{\lceil a/2\rceil}$, which extends to a character of $K^\times$ with conductor $a$ and leading
element $c$.

\begin{proposition}[Deligne]\label{prop:deligne}
Let $\theta$ be a character of $K^\times$, $K/F$ tame, with $a=a(\theta)\ge2$ and leading element $c$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\eps_K(\theta)=q_K^{\,a/2-\lceil a/2\rceil}\sum_{u\in U_K^{\lfloor a/2\rfloor}/U_K^{\lceil a/2\rceil}}
\theta^{-1}(cu)\,\psi_K(cu)$.
\item If $\beta$ is a character of $K^\times$ with $a(\beta)\le\lfloor a/2\rfloor$, then $a(\theta\beta)=a$,
$c$ is a leading element of $\theta\beta$, and $\eps_K(\theta\beta)=\beta(c)^{-1}\eps_K(\theta)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Part (ii) is the one-dimensional case of \cite[Th\'eor\`eme~4.6]{DeligneHenniart1981}, and (i) is a form of
Moy's formula \cite{Moy1986}; we recall the short argument.  Put $r=\lceil a/2\rceil$ and write $u\in U_K/U_K^a$
as $u=u_0(1+x)$ with $u_0\in U_K/U_K^r$ and $x\in\fp_K^r/\fp_K^a$.  Then
$\theta^{-1}(cu)\psi_K(cu)=\theta^{-1}(cu_0)\psi_K(cu_0)\,\psi_K(c(u_0-1)x)$.  The sum of the last factor over $x$
vanishes unless $u_0\in U_K^{a-r}$, and is then $q_K^{a-r}$; with Proposition~\ref{E:tate} this gives (i).  In
(ii), $\beta$ is trivial on $U_K^{\lfloor a/2\rfloor}$, which contains $U_K^r$ and $U_K^{a-1}$; so
$a(\theta\beta)=a$, $c$ is a leading element of $\theta\beta$, and in (i) each term for $\theta\beta$ is
$\beta(c)^{-1}$ times the corresponding term for $\theta$.
\end{proof}

\begin{lemma}[leading elements under tame norms]\label{lem:pullback}
Let $L/K$ be a finite tame extension of finite extensions of $F$, with $K/F$ tame and $e=e(L/K)$, and let
$\theta$ be a character of $K^\times$ and $\theta_L=\theta\circ\Nm_{L/K}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $h=d(\theta)\ge1$ and $b$ is a leading element of $\theta$, then $d(\theta_L)=eh$ and
$\theta_L(1+x)=\psi_L(bx)$ for every $x\in L$ with $v_L(x)>eh/2$.  In particular $b$ is a leading
element of $\theta_L$.
\item If $a(\theta)\le1$, then $\theta_L$ is trivial on $U_L^1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Compare \cite{AdrianStevens2026}.  (i) The depth is Lemma~\ref{D:res}, with $\theta_L=\theta|_{W_L}$ by
Proposition~\ref{C:norm}.  Let $x\in\fp_L^m$ with $m>eh/2$.  By \eqref{eq:tracenorm},
$\Nm_{L/K}(1+x)\in(1+\Tr_{L/K}x)\,U_K^{\lceil2m/e\rceil}$, and $\lceil2m/e\rceil\ge h+1=a(\theta)$; moreover
$\Tr_{L/K}x\in\fp_K^{\lceil m/e\rceil}$ with $\lceil m/e\rceil\ge\lfloor h/2\rfloor+1=\lceil a(\theta)/2\rceil$.
Hence $\theta_L(1+x)=\theta(1+\Tr_{L/K}x)=\psi_K(b\Tr_{L/K}x)=\psi_L(bx)$.  As $v_L(b)=-eh=1-a(\theta_L)$ and
$\lceil a(\theta_L)/2\rceil>eh/2$, $b$ is a leading element of $\theta_L$.  (ii) $\Nm_{L/K}(U_L^1)\subset U_K^1$
by \eqref{eq:tracenorm}.
\end{proof}

\begin{lemma}[determinants of induced characters]\label{lem:det}
Let $H$ be a subgroup of finite index of a group $G$, $\theta$ a character of $H$, and
$\Ver:G\to H^{\mathrm{ab}}$ the transfer.  Then $\det(\Ind_H^G\theta)(g)=\sgn_{G/H}(g)\,\theta(\Ver g)$, where
$\sgn_{G/H}(g)$ is the sign of the permutation of $G/H$ induced by $g$.  Consequently, if $E/F$ is a finite
separable extension and $\xi,\xi'$ are characters of $E^\times$ with
$\xi|_{F^\times}=\xi'|_{F^\times}$, then $\det\Ind_{E/F}\xi=\det\Ind_{E/F}\xi'$.
\end{lemma}
\begin{proof}
The first assertion is Gallagher's formula \cite{Gallagher1965}: write $gg_i=g_{\pi(i)}h_i(g)$ for
representatives $g_i$ of $G/H$; the matrix of $g$ in the basis of functions supported on the cosets $g_iH$ is
monomial, with permutation $\pi$ and entries $\theta(h_i(g))$, and $\prod_ih_i(g)$ represents $\Ver(g)$.  For the
second, apply the first to $W_E\subset W_F$ and use Proposition~\ref{C:ver}.
\end{proof}

\begin{lemma}[Mackey]\label{lem:mackey}
Let $E/F$ be a finite Galois extension, $K/F$ a finite separable extension, $L=EK$, $\xi$ a character of
$E^\times$, and $\rho$ a representation of $W_K$.  For $g\in\Gal(E/F)$ put $\xi^g=\xi\circ g$.  There is a set
$\Gamma\subset\Gal(E/F)$ of representatives of $\Gal(E/F)/\Gal(E/E\cap K)$ such that
\[\Ind_{E/F}\xi\otimes\Ind_{K/F}\rho\ \cong\ \bigoplus_{g\in\Gamma}\Ind_{L/F}\bigl(\xi^g_L\otimes\rho|_{W_L}\bigr),
\qquad \xi^g_L=\xi^g\circ\Nm_{L/E}.\]
\end{lemma}
\begin{proof}
For tame inductions this is in \cite{ALST2018}.  By the projection formula, the left side is
$\Ind_{W_K}^{W_F}\bigl((\Ind_{W_E}^{W_F}\xi)|_{W_K}\otimes\rho\bigr)$.  Mackey's formula
\cite{SerreLinearReps1977}, whose proof applies to subgroups of finite index, gives
$(\Ind_{W_E}^{W_F}\xi)|_{W_K}\cong\bigoplus_s\Ind_{W_L}^{W_K}(\xi^{(s)}|_{W_L})$, where
$W_K\cap sW_Es^{-1}=W_K\cap W_E=W_L$, as $W_E$ is normal, $\xi^{(s)}(h)=\xi(s^{-1}hs)$, and $s$ runs over
representatives of the double cosets $W_K\backslash W_F/W_E$, that is, of the right cosets $W_KW_E\backslash W_F$;
the image of $W_KW_E$ in $\Gal(E/F)$ is $\Gal(E/E\cap K)$.  By Proposition~\ref{C:conj} and
Proposition~\ref{C:norm}, $\xi^{(s)}|_{W_L}$ corresponds to $\xi^g\circ\Nm_{L/E}$ with $g=s^{-1}|_E$.  Conclude
by transitivity of induction and the projection formula.
\end{proof}

\subsection{The Langlands dictionary}\label{ss:llc}

\begin{lemma}\label{lem:Lfactor}
Let $\sigma,\tau$ be irreducible representations of $W_F$ with $\dim\tau<\dim\sigma$.  Then
$(\sigma\otimes\tau)^{I_F}=0$; hence $L(s,\sigma\otimes\tau)=1$ and $L(s,\sigma^\vee\otimes\tau^\vee)=1$.
\end{lemma}
\begin{proof}
The group $W_F/I_F\cong\Z$ acts on $\Hom_{I_F}(\tau^\vee,\sigma)\cong(\sigma\otimes\tau)^{I_F}$; if this space is
non-zero, an eigenvector of a generator is a non-zero $W_F$-homomorphism $\tau^\vee\otimes\omega\to\sigma$ for an
unramified character $\omega$, an isomorphism by Schur's lemma, which is impossible as $\dim\tau<\dim\sigma$.
The same applies to $\sigma^\vee,\tau^\vee$, and $L(s,\rho)=\det(1-q^{-s}\Phi\mid\rho^{I_F})^{-1}$.
\end{proof}

\begin{proposition}\label{prop:llc}
Let $n\ge2$.  The Luo--Stevens conjecture in dimension $n$ does not depend on $\psi$, and
under the local Langlands correspondence for $\GL_r(F)$, $1\le r\le n$, it is equivalent to the Luo--Stevens
conjecture for $\GL_n(F)$.
\end{proposition}
\begin{proof}
Every non-trivial additive character is $\psi(\beta\,\cdot)$ with $\beta\in F^\times$.  By Proposition~\ref{E:psi}, changing
$\psi$ to $\psi(\beta\,\cdot)$ multiplies $\eps(s,\sigma\otimes\tau,\psi)$ by
$\det(\sigma\otimes\tau)(\beta)\,|\beta|^{n\dim\tau(s-1/2)}$, and
$\det(\sigma\otimes\tau)=(\det\sigma)^{\dim\tau}(\det\tau)^n$ is the same for $\sigma'$ when
$\det\sigma=\det\sigma'$.  This proves the first assertion.

The correspondence (the main theorems of \cite{LaumonRapoportStuhler1993} in positive characteristic and of
\cite{HarrisTaylor2001} and \cite{Henniart2000} in characteristic zero) is a bijection
$\pi\mapsto\sigma_\pi$ from the irreducible supercuspidal representations of $\GL_r(F)$ onto the irreducible
$r$-dimensional representations of $W_F$; the central character of $\pi$ corresponds to $\det\sigma_\pi$; and
$L(s,\pi\times\tau)=L(s,\sigma_\pi\otimes\sigma_\tau)$, $\eps(s,\pi\times\tau,\psi)=
\eps(s,\sigma_\pi\otimes\sigma_\tau,\psi)$, hence also the gamma factors agree.  It preserves depth
\cite[Theorem~2.9]{ABPS2016}, the depth of a parameter being defined as above
and that of $\pi$ being the Moy--Prasad depth.  This equals the depth $m/e(E|F)$, $E=F[\beta]$, of Luo and Stevens: by
\cite[Proposition~2.5]{ABPS2016} and the proof of \cite[Proposition~2.6]{ABPS2016}, the Moy--Prasad depth is
$m/e(\mathfrak A|\cO_F)$ for the simple stratum $[\mathfrak A,m,0,\beta]$ of a maximal simple type in $\pi$, and
for such a type $E^\times$ normalizes $\mathfrak A$ and $\mathfrak A\cap\mathrm{End}_E(V)$ is a maximal
$\cO_E$-order, hence the lattice chain of $\mathfrak A$ is $(\vp_E^i\Lambda)_{i\in\Z}$ for an $\cO_E$-lattice
$\Lambda$ and $e(\mathfrak A|\cO_F)=e(E|F)$ \cite[\S1.2]{BushnellKutzko1993}.  For $r\le\lfloor n/2\rfloor<n$,
Lemma~\ref{lem:Lfactor} shows that $\gamma(s,\pi\times\tau,\psi)=\eps(s,\sigma_\pi\otimes\sigma_\tau,\psi)$.
Finally $\psi_F$ in the Luo--Stevens conjecture has level one.
\end{proof}

\section{Twists of dimension up to \texorpdfstring{$n-2$}{n-2}}\label{sec:B}

Throughout this section $n\ge2$, the residue characteristic satisfies $p>n$, and $F$ contains the group
$\mu_n$ of $n$-th roots of unity, so that $q_F\equiv1\pmod n$.  We fix a uniformizer $\vp$ of $F$.  Let
$E=F(t)$ with $t^n=\vp$.  Then $E/F$ is cyclic and totally ramified of degree $n$, and tame; $t$ is a
uniformizer of $E$, $k_E=k_F$, and $\Gal(E/F)$ is generated by $g_0:t\mapsto\zeta t$ for a primitive $n$-th
root of unity $\zeta$.  Since $p\nmid n$, reduction is injective on $\mu_n$.  The Teichm\"uller group
$\mu_{q-1}(F)$ is also that of $E$, and
\begin{equation}\label{eq:Edecomp}
E^\times=t^{\Z}\times\mu_{q-1}(F)\times U_E^1,\qquad U_F^1\subset U_E^n .
\end{equation}
For $\theta$ a character of $E^\times$ and $g\in\Gal(E/F)$ put $\theta^g=\theta\circ g$.  By Mackey's
criterion (\cite[\S7.4]{SerreLinearReps1977}, with Frobenius reciprocity), $\Ind_{E/F}\theta$ is irreducible
if and only if $\theta^g\ne\theta$ for all $g\ne1$, and $\Ind_{E/F}\theta\cong\Ind_{E/F}\theta'$ if and only if
$\theta'=\theta^g$ for some $g$.  Since $\psi_E\circ g=\psi_E$, if $c$ is a leading element of $\theta$ then
$g^{-1}(c)$ is a leading element of $\theta^g$:
\begin{equation}\label{eq:leadconj}
\theta^g(1+x)=\theta(1+g(x))=\psi_E(c\,g(x))=\psi_E(g^{-1}(c)\,x).
\end{equation}

\subsection{The construction}

\begin{construction}\label{con:B}
Let $M\ge1$ be an integer with $W:=nM-1\ge3$, and put $c=t^{-W}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\xi$ be a character of $E^\times$ with $a(\xi)=W+1$, leading element $c$, and $\xi(t)=1$.  It
exists by \S\ref{ss:eps}, since $v_E(c)=1-(W+1)$, and its value at $t$ may be changed freely by
\eqref{eq:Edecomp}.
\item Choose $a_0\in k_F$ with $\lambda(a_0)\ne1$, and let $\mu$ be the character of $E^\times$ trivial on $t$, on
$\mu_{q-1}(F)$, and on $U_E^2$, with $\mu(1+xt)=\lambda(a_0\bar x)$ for $x\in\cO_F$; this is a character of
$U_E^1/U_E^2\cong k_F$, extended by \eqref{eq:Edecomp}.  Then $a(\mu)=2$ and $\mu(1+t)=\lambda(a_0)\ne1$.
\item Put $\xi'=\xi\mu$, $R=\Ind_{E/F}\xi$, and $R'=\Ind_{E/F}\xi'$.
\end{enumerate}
\end{construction}

\begin{lemma}\label{lem:Bbasic}
In Construction~\ref{con:B}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $a(\xi')=W+1$, and $c$ is a leading element of $\xi'$;
\item $R$ and $R'$ are irreducible and $R\not\cong R'$;
\item $\det R=\det R'$;
\item $a(R)=a(R')=W+n$ and $d(R)=d(R')=W/n=M-1/n$;
\item $R$ and $R'$ are twist-minimal: $d(R\otimes\chi)=\max(d(R),d(\chi))$ for every character $\chi$ of
$F^\times$, and likewise for $R'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is Proposition~\ref{prop:deligne}(ii), since $a(\mu)=2\le\lfloor(W+1)/2\rfloor$ for $W\ge3$.

(ii) Let $1\ne g=g_0^i\in\Gal(E/F)$.  By \eqref{eq:leadconj}, $\xi^g$ and $\xi'^g$ have the leading element
$g^{-1}(c)=\zeta^{iW}c$.  Leading elements of a character form one coset modulo $U_E^{\lfloor(W+1)/2\rfloor}
\subset U_E^1$, and $\zeta^{iW}\not\equiv1\pmod{\fp_E}$ because $\gcd(W,n)=1$, $n\nmid i$, and reduction is
injective on $\mu_n$.  So none of $\xi^g,\xi'^g$ ($g\ne1$) equals $\xi$ or $\xi'$; together with $\xi'\ne\xi$
($\mu\ne1$) this gives (ii) by Mackey's criterion.

(iii) By \eqref{eq:Edecomp}, $F^\times=\vp^{\Z}\times\mu_{q-1}(F)\times U_F^1$ with $\vp=t^n$ and
$U_F^1\subset U_E^n\subset U_E^2$; so $\mu|_{F^\times}=1$ and $\xi|_{F^\times}=\xi'|_{F^\times}$.  Apply
Lemma~\ref{lem:det}.

(iv) $a(R)=a(\xi)+d_{E/F}=(W+1)+(n-1)$ by \eqref{eq:condind}, and Lemma~\ref{D:cond} gives the depth.  The same holds
for $R'$ by (i).

(v) The depth of a character is an integer, hence different from $M-1/n$; apply Lemma~\ref{D:twist}.  (Compare
\cite[Th\'eor\`eme~1.5]{Henniart1980}.)
\end{proof}

\subsection{The norm polynomial}

\begin{lemma}\label{lem:normpoly}
Let $K/F$ be a finite separable extension of degree $k$, and $b\in K$ with $v_F(b)>-M$ (we allow $b=0$).
Put $P(X)=\prod_{\iota}(X+\iota(b))$, the product over the $F$-embeddings $\iota:K\to\overline{F}$.  Then
$P\in F[X]$, and
\[P(c)\in c^k\,U_E^{\,n-k}\qquad\text{if }k<n .\]
\end{lemma}
\begin{proof}
Write $P(X)=X^k+\sum_{j=1}^kA_jX^{k-j}$.  The coefficient $A_j$ is the $j$-th elementary symmetric function of
the conjugates $\iota(b)$, all of valuation $v_F(b)>-M$; so $A_j\in F$ and either $A_j=0$ or
$v_F(A_j)>-jM$.  Since $v_F(A_j)$ is an integer, $v_F(A_j)\ge1-jM$.  Hence
\[v_E(A_jc^{-j})=n\,v_F(A_j)+jW\ \ge\ n(1-jM)+j(nM-1)=n-j\ \ge\ n-k\qquad(1\le j\le k),\]
and $P(c)=c^k\bigl(1+\sum_jA_jc^{-j}\bigr)\in c^kU_E^{n-k}$.
\end{proof}

\subsection{Twisting by tame inductions}

\begin{proposition}\label{prop:bookkeeping}
Let $K/F$ be a finite tame extension of degree $k$, $\chi$ a character of $K^\times$, and
$\tau=\Ind_{K/F}\chi$.  Suppose $d(\tau)<W/n$, and let $b$ be a leading element of $\chi$ if $a(\chi)\ge2$,
and $b=0$ if $a(\chi)\le1$.  Let $L=EK$, $e=e(L/E)$, and let $\Gamma$ be as in Lemma~\ref{lem:mackey}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R\otimes\tau\cong\bigoplus_{g\in\Gamma}\Ind_{L/F}\theta_g$ and
$R'\otimes\tau\cong\bigoplus_{g\in\Gamma}\Ind_{L/F}\theta'_g$, with
$\theta_g=\xi^g_L\chi_L$ and $\theta'_g=\theta_g\,\mu^g_L$, where $\chi_L=\chi\circ\Nm_{L/K}$.
\item For each $g\in\Gamma$: $a(\theta_g)=a(\theta'_g)=eW+1$; $g^{-1}(c)+b$ is a leading element of
$\theta_g$; and $\eps_L(\theta'_g)=\mu^g_L\bigl(g^{-1}(c)+b\bigr)^{-1}\eps_L(\theta_g)$.
\item $a(R\otimes\tau)=a(R'\otimes\tau)$ and, with $P$ as in Lemma~\ref{lem:normpoly},
\[\frac{\eps(s,R'\otimes\tau,\psi)}{\eps(s,R\otimes\tau,\psi)}=\mu\bigl(P(c)\bigr)^{-1}\qquad(s\in\C).\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) is Lemma~\ref{lem:mackey}, with $\xi'^g_L=\xi^g_L\mu^g_L$.

(ii) The field $L$ is tame over $F$, so $\psi_L$ has level one, $e(L/F)=ne$, and $e(L/K)=ne/e(K/F)$.  By
\eqref{eq:leadconj}, $\xi^g$ has depth $W$ and leading element $g^{-1}(c)$, and by
Lemma~\ref{lem:pullback}(i), $\xi^g_L(1+x)=\psi_L(g^{-1}(c)x)$ for $v_L(x)>eW/2$.  By
Lemma~\ref{lem:probes}(i), $d(\chi)=e(K/F)\,d(\tau)$, so $e(L/K)\,d(\chi)=ne\,d(\tau)<eW$.  If $a(\chi)\ge2$,
Lemma~\ref{lem:pullback}(i) gives $\chi_L(1+x)=\psi_L(bx)$ for $v_L(x)>e(L/K)d(\chi)/2$, in particular for
$v_L(x)>eW/2$; if $a(\chi)\le1$ the same holds with $b=0$ by Lemma~\ref{lem:pullback}(ii).  Hence
$\theta_g(1+x)=\psi_L((g^{-1}(c)+b)x)$ for $v_L(x)>eW/2$, that is, for $x\in\fp_L^{\lceil(eW+1)/2\rceil}$.
Since $v_L(b)=-ne\,d(\tau)>-eW=v_L(g^{-1}(c))$, the element $g^{-1}(c)+b$ has valuation $-eW$; so
$a(\theta_g)=eW+1$ and $g^{-1}(c)+b$ is a leading element.  Next, $\mu^g$ is trivial on $U_E^2$, and
$\Nm_{L/E}(U_L^{e+1})\subset U_E^2$ by \eqref{eq:tracenorm}; so $a(\mu^g_L)\le e+1$.  If $e=1$, then $e+1=2\le
\lfloor(W+1)/2\rfloor$; if $e\ge2$, then $e+1\le3e/2\le eW/2$.  In both cases $a(\mu^g_L)\le\lfloor
a(\theta_g)/2\rfloor$, and Proposition~\ref{prop:deligne}(ii) gives the rest of (ii).

(iii) By \eqref{eq:condind}, $a(\Ind_{L/F}\theta)=f(L/F)(a(\theta)+d_{L/F})$, so the conductors of the summands,
hence of $R\otimes\tau$ and $R'\otimes\tau$, agree.  By \eqref{eq:sdep} it suffices to compare the values at
$s=\frac12$, and by Proposition~\ref{E:add}, Proposition~\ref{E:ind}, and (ii) the quotient is
$\prod_{g\in\Gamma}\mu^g_L(g^{-1}(c)+b)^{-1}$.  Let $P_0(X)=\prod_{\iota_0}(X+\iota_0(b))$, the product over the
$(E\cap K)$-embeddings $\iota_0:K\to\overline{F}$; its coefficients lie in $E\cap K\subset E$.  As $E/F$ is Galois,
$[L:E]=[K:E\cap K]$, and the $E$-embeddings of $L$ restrict bijectively to these $\iota_0$; so
$\Nm_{L/E}(X+b)=P_0(X)$ for $X\in E$.  Hence
\[\mu^g_L\bigl(g^{-1}(c)+b\bigr)=\mu\bigl(g(P_0(g^{-1}(c)))\bigr)=\mu\bigl(P_0^{g}(c)\bigr),\]
where $P_0^g$ is obtained by applying $g$ to the coefficients.  Extend each $g\in\Gamma$ to
$\tilde g\in\Gal(\overline{F}/F)$; then $P_0^g(X)=\prod_{\iota_0}(X+\tilde g\iota_0(b))$.  The maps $\tilde g\iota_0$
($g\in\Gamma$) are exactly the $F$-embeddings of $K$, each once, because $\Gamma$ maps bijectively to the
$F$-embeddings of $E\cap K$.  Therefore $\prod_{g\in\Gamma}P_0^g(c)=P(c)$ and the quotient is
$\mu(P(c))^{-1}$.
\end{proof}

\subsection{Proofs of Theorem~\ref{thmRank} for \texorpdfstring{$nM\ge4$}{nM>=4} and of Theorem~\ref{thmSharp}}\label{ss:proofB}
Assume $n\ge3$ and $W=nM-1\ge3$, that is, $(n,M)\ne(3,1)$, and let $R,R'$ be as in Construction~\ref{con:B}.
Parts (i) and (ii) of Theorem~\ref{thmRank} are Lemma~\ref{lem:Bbasic}.

(iii) Let $\tau$ be irreducible with $k=\dim\tau\le n-2$ and $d(\tau)<M$.  As $k<p$,
Lemma~\ref{lem:probes}(i) gives $\tau\cong\Ind_{K/F}\chi$ with $K/F$ tame of degree $k$ and
$d(\tau)=d(\chi)/e(K/F)$.  Since $d(\chi)$ is an integer and $d(\chi)<e(K/F)M$, we get $d(\chi)\le
e(K/F)M-1$, so $d(\tau)\le M-1/e(K/F)\le M-1/k<M-1/n=W/n$.  Proposition~\ref{prop:bookkeeping} applies.  If
$b\ne0$, then $v_K(b)=-d(\chi)$, so $v_F(b)=-d(\tau)>-M$.  By Lemma~\ref{lem:normpoly} with $n-k\ge2$,
$P(c)\in c^kU_E^2$; as $\mu$ is trivial on $t$ and on $U_E^2$, $\mu(P(c))=1$, and the epsilon functions agree.

(iv) Let $\chi$ be a character of $F^\times$ with $a(\chi)=M+1$ and leading element $\vp^{-M}=t^{-nM}$.  By
Lemma~\ref{lem:pullback}(i), $\chi_E$ has depth $nM>W$ and $\chi_E(1+x)=\psi_E(t^{-nM}x)$ for $v_E(x)>nM/2$;
on the same set $\xi(1+x)=\psi_E(cx)$.  So $\xi\chi_E$ has conductor $nM+1$ and leading element
$t^{-nM}+t^{-W}=t^{-nM}(1+t)$.  As $a(\mu)=2\le\lfloor(nM+1)/2\rfloor$, Proposition~\ref{prop:deligne}(ii) and
Proposition~\ref{E:ind} give
\[\frac{\eps(\frac12,R'\otimes\chi,\psi)}{\eps(\frac12,R\otimes\chi,\psi)}
=\frac{\eps_E(\xi\chi_E\mu)}{\eps_E(\xi\chi_E)}=\mu\bigl(t^{-nM}(1+t)\bigr)^{-1}=\mu(1+t)^{-1}\ne1. \]
This proves Theorem~\ref{thmRank} when $(n,M)\ne(3,1)$.

\begin{proof}[Proof of Theorem~\ref{thmSharp}]
(i) Take $n=2$; then $\mu_2\subset F$ and $p>2$, and $W=2M-1\ge3$ because $M\ge2$.  Construction~\ref{con:B} and
Lemma~\ref{lem:Bbasic} give $R\not\cong R'$ with equal determinants and depth $M-\frac12$.  Let $\chi$ be a
character with $d(\chi)\le M-2<W/2$.  Proposition~\ref{prop:bookkeeping} applies with $K=F$, $k=1$,
$\Gamma=\{1\}$, and $P(c)=c+b$.  If $b\ne0$, then $v_F(b)=-d(\chi)\ge2-M$, so
$v_E(b/c)=2v_F(b)+W\ge3$, and $\mu(c+b)=\mu(c)\mu(1+b/c)=1$.  For the last assertion let $\chi$ have depth
$M-1$ and leading element $\vp^{1-M}=t^{2-2M}$; then $d(\chi)<W/2$, and Proposition~\ref{prop:bookkeeping}
gives the quotient $\mu(c+t^{2-2M})^{-1}=\mu(1+t)^{-1}\ne1$.

(ii) Choose an integer $M\ge2$ with $C(M-\frac12)<M-1$; this is possible since $C<1$.  The characters of depth at
most $C(M-\frac12)$ have depth at most $M-2$, and (i) applies.
\end{proof}

\section{The depth-\texorpdfstring{$2/n$}{2/n} pairs}\label{ss:C}
In this section $n\ge3$ is odd, $k=(n-1)/2$, and $F$, $E=F(t)$ are as in Section~\ref{sec:B}.  For a finite
extension $K/F$ and $b\in k_F$ define a function on $U^1_{EK}$, $EK=K(t)$, by
\[\xi_{b,K}(1+xt+yt^2+z)=\lambda_K\bigl(b\bar x+n(\bar y-\bar x^2/2)\bigr)\qquad(x,y\in\cO_K,\ z\in\fp_{EK}^3),\]
where $\lambda_K=\lambda\circ\Tr_{k_K/k_F}$; we write $\xi_b=\xi_{b,F}$, a function on $U_E^1$.  For $n=3$
this is, up to the normalization of the additive character and a rescaling of $b$, the character $\lambda_b$ of
\cite[\S3]{Koide2026}.

\begin{lemma}\label{lem:xib}
Let $K/F$ be a finite unramified extension and $L=EK=K(t)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every element of $U_L^1$ can be written $1+xt+yt^2+z$ as above, and $\xi_{b,K}$ is a well-defined
character of $U_L^1$, trivial on $U_L^3$.
\item Extend $\xi_b$ to $E^\times$ by $\xi_b(t)=1$ and $\xi_b(\mu_{q-1}(F))=1$.  Then
$\xi_b\circ\Nm_{L/E}=\xi_{b,K}$ on $U_L^1$, and $\xi_b\circ\Nm_{L/E}$ is trivial on $t$ and on the
Teichm\"uller group of $L$.
\item $a(\xi_b)=3$, and $t^{-2}$ is a leading element of $\xi_b\circ\Nm_{L/E}$ (for $K=F$, of $\xi_b$).
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $L/K$ is totally ramified with uniformizer $t$, so $\cO_L=\cO_K[t]$ and every element of $U_L^1$ is
$1+xt+yt^2$ modulo $\fp_L^3$ with $x,y\in\cO_K$.  Changing $x$ or $y$ by an element of $\fp_K\subset
\fp_L^n\subset\fp_L^3$ changes the element by a factor in $U_L^3$; so $U_L^1/U_L^3$ is identified with the
set of pairs $(\bar x,\bar y)\in k_K^2$, with the product
$(1+xt+yt^2)(1+x't+y't^2)\equiv1+(x+x')t+(y+y'+xx')t^2\pmod{\fp_L^3}$.
The map $\phi(x,y)=bx+n(y-x^2/2)$ satisfies $\phi(x+x',y+y'+xx')=\phi(x,y)+\phi(x',y')$ ($2$ is invertible as
$p>n\ge3$), so $\xi_{b,K}=\lambda_K\circ\phi$ is a character of $U_L^1/U_L^3$.

(ii) $L/E$ is unramified, and $\Gal(L/E)$ is identified with $\Gal(K/F)$, acting on the coefficients and fixing
$t$.  For $u=1+xt+yt^2$ with $x,y\in\cO_K$, the conjugates are $u_i=1+x_it+y_it^2$ with $x_i,y_i$ the
conjugates of $x,y$, and by the product rule $\Nm_{L/E}(u)\equiv1+Xt+Yt^2$ modulo $\fp_L^3\cap E=\fp_E^3$,
with $X=\sum_ix_i$ and $Y=\sum_iy_i+\sum_{i<j}x_ix_j$ in $\cO_F$.  Since
$Y-X^2/2=\sum_i(y_i-x_i^2/2)$, we get $\phi(X,Y)=\sum_i\phi(x_i,y_i)$, and $\lambda(\sum_i\bar\phi(x_i,y_i))
=\lambda_K(\bar\phi(x,y))$.  Moreover $\Nm_{L/E}(t)=t^{[L:E]}$, and the norm of a root of unity of order prime
to $p$ is again a root of unity of order prime to $p$, on which $\xi_b$ is trivial.

(iii) For $z\in\fp_L^2$ write $1+z\equiv1+yt^2\pmod{\fp_L^3}$; then
$\xi_{b,K}(1+z)=\lambda_K(n\bar y)$, while $\psi_L(t^{-2}z)=\psi_L(y)\psi_L(t^{-2}(z-yt^2))=\psi_K(ny)
=\lambda_K(n\bar y)$, because $t^{-2}\fp_L^3=\fp_L$ lies in the kernel of $\psi_L$, $\Tr_{L/K}y=ny$, and
$\psi_K(w)=\lambda_K(\bar w)$ for $w\in\cO_K$ ($K/F$ unramified).  As $n$ is invertible in $k_F$, this
character of $U_L^2$ is non-trivial; so the conductor is $3$ and $t^{-2}$ is a leading element.
\end{proof}

\begin{proposition}\label{prop:Cbasic}
Let $R_b=\Ind_{E/F}\xi_b$ for $b\in k_F$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R_b$ is irreducible, $a(R_b)=n+2$, and $d(R_b)=2/n$; $R_b$ is twist-minimal; $\det R_b=\det R_{b'}$ for
all $b,b'$; and $R_b\cong R_{b'}$ if and only if $b=b'$.
\item For every representation $\tau$ of $W_F$ of depth zero,
$\eps(s,R_b\otimes\tau,\psi)=\eps(s,R_{-b}\otimes\tau,\psi)$.
\end{enumerate}
\end{proposition}

Part (ii) is in substance contained in \cite{Koide2026}.

\begin{proof}
(i) By Lemma~\ref{lem:xib}(iii), $a(\xi_b)=3$, so $a(R_b)=3+(n-1)$ by \eqref{eq:condind} and $d(R_b)=2/n$ by
Lemma~\ref{D:cond}.  Let $g=g_0^i\ne1$.  By \eqref{eq:leadconj}, $\xi_b^g$ has leading element $\zeta^{2i}t^{-2}$,
and $\zeta^{2i}\not\equiv1\pmod{\fp_E}$ because $n$ is odd; so $\xi_b^g\ne\xi_{b'}$ for all $b'$, and $R_b$ is
irreducible.  As $\xi_b\ne\xi_{b'}$ for $b\ne b'$ ($\lambda$ is non-trivial), $R_b\cong R_{b'}$ only if
$b=b'$.  The character $\xi_b$ is trivial on $F^\times$ by \eqref{eq:Edecomp}, since
$U_F^1\subset U_E^3$; Lemma~\ref{lem:det} gives the equality of determinants.  Twist-minimality follows from
Lemma~\ref{D:twist}, as in Lemma~\ref{lem:Bbasic}(v).

(ii) By Proposition~\ref{E:add} we may assume $\tau$ irreducible.  By Lemma~\ref{lem:probes}(ii), $\tau\cong\Ind_{K/F}\chi$
with $K/F$ unramified of degree $m$, say, and $a(\chi)\le1$.  As $E/F$ is totally ramified and $K/F$
unramified, $E\cap K=F$, and Lemma~\ref{lem:mackey} gives $R_b\otimes\tau\cong\Ind_{L/F}(\theta_b)$ with $L=EK$
and $\theta_b=(\xi_b)_L\chi_L$.  By Lemma~\ref{lem:pullback}(ii), $\chi_L$ is trivial on $U_L^1$, so
$a(\chi_L)\le1=\lfloor3/2\rfloor$, and by Lemma~\ref{lem:xib}(iii) and Proposition~\ref{prop:deligne}(ii),
$a(\theta_b)=3$ and $\eps_L(\theta_b)=\chi_L(t^{-2})^{-1}\eps_L((\xi_b)_L)$.  Proposition~\ref{prop:deligne}(i),
with $c=t^{-2}$ and representatives $1+xt$ ($x\in\cO_K$) of $U_L^1/U_L^2$, and Lemma~\ref{lem:xib}(ii) give
\[\eps_L((\xi_b)_L)=q_L^{-1/2}\sum_{x}(\xi_b)_L(1+xt)^{-1}\,\psi_L(t^{-2})\,\psi_L(xt^{-1})
=q_L^{-1/2}\sum_{\bar x\in k_K}\lambda_K\bigl(n\bar x^2/2-b\bar x\bigr),\]
because $\Tr_{L/K}(t^{-1})=\Tr_{L/K}(t^{-2})=0$ (the conjugates of $t$ over $K$ are the $\zeta^jt$, and $n\ge3$).
The substitution $\bar x\mapsto-\bar x$ shows that this sum is the same for $b$ and $-b$.  By
Proposition~\ref{E:ind} and \eqref{eq:sdep}, the epsilon functions of $R_b\otimes\tau$ and $R_{-b}\otimes\tau$ agree.
\end{proof}

\begin{proposition}\label{prop:sepC}
Let $b\in k_F^\times$, let $v,w\in U_F$, let $K=F(\vp_K)$ with $\vp_K^k=v\vp$ (recall $\vp=t^n$), let $\chi$ be
a character of $K^\times$ of depth one with leading element $w\vp_K^{-1}$, and put $\tau=\Ind_{K/F}\chi$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\tau$ is irreducible, of dimension $k$ and depth $1/k=2/(n-1)=\frac{n}{n-1}\,d(R_b)$.
\item $a(R_b\otimes\tau)=a(R_{-b}\otimes\tau)$ and
\[\frac{\eps(\frac12,R_b\otimes\tau,\psi)}{\eps(\frac12,R_{-b}\otimes\tau,\psi)}
=\lambda\bigl((-1)^k\,2b\,\bar v\,\bar w^{-k}\bigr).\]
\item For every $w$ there is $v$ for which this quotient is not $1$; if $k_F=\mathbb F_p$, it is not $1$
for any $v,w$.
\end{enumerate}
\end{proposition}

Every character of $K^\times$ of depth one has a leading element of the form $w\vp_K^{-1}$ with $w\in U_F$,
since $k_K=k_F$ and the leading elements form a coset of $U_K^1$; and every tame totally ramified extension of
$F$ of degree $k$ is of the form $F(\vp_K)$ above.  For $n=3$ we have $k=1$, $K=F$, and $\tau=\chi$, with leading
element $(w/v)\vp^{-1}$.

\begin{proof}
(i) The polynomial $X^k-v\vp$ is Eisenstein, so $K/F$ is totally ramified of degree $k$, and it is tame
because $k<n<p$.  By Lemma~\ref{lem:inddepth}, $d(\tau)=d(\chi)/k=1/k$, and $1/k=\frac{n}{n-1}\cdot\frac2n$.
Suppose that $\tau$ is reducible.  It is semisimple (it is induced from a character of a subgroup of finite
index; \cite[\S28.7]{BushnellHenniart2006}), and the depth of a direct sum is the largest depth of its summands, so some irreducible constituent
$\sigma$ of $\tau$ has depth $1/k$ and dimension $j<k$; but $d(\sigma)>0$ forces $d(\sigma)\ge1/j>1/k$ by
Lemma~\ref{lem:probes}(iii), a contradiction.

(ii) Since $n-2k=1$, the degrees $n$ and $k$ of the totally ramified extensions $E/F$ and $K/F$ are coprime.
The ramification index of $L=EK$ over $F$ is divisible by $n$ and by $k$, hence by $nk\ge[L:F]$; so $L/F$ is
totally ramified of degree $nk$, $E\cap K=F$, $e(L/E)=k$, and $e(L/K)=n$.  As $E/F$ is Galois,
Lemma~\ref{lem:mackey} applies with $\Gamma=\{1\}$:
\[R_{\pm b}\otimes\tau\cong\Ind_{L/F}\theta_{\pm b},\qquad\theta_{\pm b}=(\xi_{\pm b})_L\,\chi_L.\]
By Lemma~\ref{lem:xib}(iii), $\xi_{\pm b}$ has depth $2$ and leading element $t^{-2}$; by
Lemma~\ref{lem:pullback}(i) for $L/E$, $(\xi_{\pm b})_L(1+x)=\psi_L(t^{-2}x)$ whenever $v_L(x)>k$.  By the
same lemma for $L/K$, $\chi_L(1+x)=\psi_L(w\vp_K^{-1}x)$ whenever $v_L(x)>n/2$, that is $v_L(x)\ge k+1$.  Hence
\[\theta_{\pm b}(1+x)=\psi_L(Cx)\quad\text{for }v_L(x)\ge k+1,\qquad C=w\vp_K^{-1}+t^{-2}.\]
Here $v_L(\vp_K)=n$ and $v_L(t)=k$, so $v_L(C)=-n$.  As $\psi_L$ has level one, $x\mapsto\psi_L(Cx)$ is
trivial on $\fp_L^{n+1}$ and not on $\fp_L^n$; since $k+1\le n$, $a(\theta_{\pm b})=n+1$, and since
$\lceil(n+1)/2\rceil=k+1$, $C$ is a leading element of $\theta_{\pm b}$.

The character $\mu=\xi_b/\xi_{-b}$ satisfies $\mu(1+xt+yt^2)=\lambda(2b\bar x)$ for $x,y\in\cO_F$, so it has
conductor $2$ and depth $1$; it is trivial on $t$ and on $\mu_{q-1}(F)$, and on $U_F^1\subset U_E^n\subset
U_E^2$, hence on $F^\times$.  By Lemma~\ref{lem:pullback}(i), $\mu_L=\mu\circ\Nm_{L/E}$ has depth $k$, so
$a(\mu_L)=k+1=\lfloor(n+1)/2\rfloor$.  As $\theta_b=\theta_{-b}\mu_L$, Proposition~\ref{prop:deligne}(ii) gives
$a(\theta_b)=a(\theta_{-b})$ and
\[\eps_L(\theta_b)=\mu(\Nm_{L/E}C)^{-1}\,\eps_L(\theta_{-b}).\]
Since $L=E(\vp_K)$ and $[L:E]=k$, the minimal polynomial of $\vp_K$ over $E$ is $f(X)=X^k-v\vp$.  Hence
$\Nm_{L/E}(\vp_K)=(-1)^{k+1}v\vp\in F^\times$, and for $c\in E^\times$, with $\vp_1,\dots,\vp_k$ the roots of
$f$,
\[\Nm_{L/E}(1+c\vp_K)=\prod_{i=1}^k(1+c\vp_i)=(-c)^kf(-1/c)=1-(-c)^kv\vp.\]
Write $C=w\vp_K^{-1}(1+w^{-1}t^{-2}\vp_K)$.  With $c=w^{-1}t^{-2}$ and $\vp=t^{2k+1}$,
\[\Nm_{L/E}C=w^k\bigl((-1)^{k+1}v\vp\bigr)^{-1}\bigl(1-(-1)^kvw^{-k}t\bigr).\]
The first two factors lie in $F^\times$, where $\mu$ is trivial, so
$\mu(\Nm_{L/E}C)=\lambda\bigl(-(-1)^k2b\bar v\bar w^{-k}\bigr)$, and
$\eps_L(\theta_b)/\eps_L(\theta_{-b})=\lambda\bigl((-1)^k2b\bar v\bar w^{-k}\bigr)$.  By \eqref{eq:condind},
$a(R_b\otimes\tau)=a(R_{-b}\otimes\tau)$, and Proposition~\ref{E:ind}, with the same constant $\lambda^{\mathrm{ind}}_{L/F}$ on both
sides, gives the quotient at $s=\frac12$.

(iii) As $\bar v$ runs over $k_F^\times$, so does $(-1)^k2b\bar v\bar w^{-k}$ ($p$ is odd and $b\ne0$), and
the non-trivial character $\lambda$ of $k_F$ is not trivial on $k_F^\times$.  If $k_F=\mathbb F_p$, then
$\lambda(x)\ne1$ for every $x\ne0$.
\end{proof}

\begin{corollary}\label{cor:sepC}
Let $b\in k_F^\times$.  The smallest depth of an irreducible representation $\tau$ of $W_F$ with
$\dim\tau\le(n-1)/2$ and $\eps(s,R_b\otimes\tau,\psi)\ne\eps(s,R_{-b}\otimes\tau,\psi)$ is $2/(n-1)$.  It is
attained by such a $\tau$ of dimension $(n-1)/2$, and by no such $\tau$ with $\dim\tau<(n-1)/2$.
\end{corollary}
\begin{proof}
Such a $\tau$ has positive depth by Proposition~\ref{prop:Cbasic}(ii), so $d(\tau)\ge1/\dim\tau\ge2/(n-1)$ by
Lemma~\ref{lem:probes}(iii); and Proposition~\ref{prop:sepC} gives a $\tau$ of dimension $(n-1)/2$ and depth
$2/(n-1)$.  If $\dim\tau<(n-1)/2$, then $d(\tau)\ge1/\dim\tau>2/(n-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmSep}]
Proposition~\ref{prop:sepC} and Corollary~\ref{cor:sepC}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmRank} for $(n,M)=(3,1)$]
Take $b\in k_F^\times$, and put $R=R_{-b}$, $R'=R_b$.  They are non-isomorphic and twist-minimal, with equal
determinants and depth $2/3=M-1/n$ (Proposition~\ref{prop:Cbasic}(i)).  An irreducible $\tau$ with
$\dim\tau\le n-2=1$ and $d(\tau)<1$ is a character of depth zero, and Proposition~\ref{prop:Cbasic}(ii) applies.
For (iv), Proposition~\ref{prop:sepC} with $k=1$ gives a character $\tau=\chi$ of $F^\times$ of depth one with
$\eps(\frac12,R'\otimes\chi,\psi)\ne\eps(\frac12,R\otimes\chi,\psi)$.
\end{proof}

\section{The multiplicative constant}\label{sec:consequences}

\begin{proof}[Proof of Corollary~\ref{corMult}]
Let $C<n/(n-1)$.  For every $n\ge3$, take the pair of Theorem~\ref{thmRank} with $M=1$, of depth
$D=1-1/n=(n-1)/n$.  Then $C\,D<1$, so every irreducible $\tau$ with $d(\tau)\le CD$ has depth less than $1$,
and if moreover $\dim\tau\le\lfloor n/2\rfloor\le n-2$, Theorem~\ref{thmRank}(iii) applies.  For odd $n$, take
the pair $R_b,R_{-b}$ ($b\ne0$) of Proposition~\ref{prop:Cbasic}, of depth $2/n$.  An irreducible $\tau$ with
$\dim\tau=k\le(n-1)/2$ and positive depth has $d(\tau)\ge1/k\ge2/(n-1)>C\cdot2/n$ (Lemma~\ref{lem:probes}(iii));
so every $\tau$ with $d(\tau)\le C\cdot2/n$ has depth zero, and Proposition~\ref{prop:Cbasic}(ii) applies.
\end{proof}

\begin{corollary}\label{cor:sharpD}
Let $n\ge3$ and $F$ be as in Theorem~\ref{thmRank}, and let $C>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The pair $R,R'$ of Theorem~\ref{thmRank} with parameter $M$ has equal epsilon factors against every
irreducible $\tau$ with $\dim\tau\le\lfloor n/2\rfloor$ and $d(\tau)\le C\,d(R)$ if and only if
$C<nM/(nM-1)$.
\item For odd $n$ and $b\in k_F^\times$, the pair $R_b,R_{-b}$ has equal epsilon factors against every
irreducible $\tau$ with $\dim\tau\le\lfloor n/2\rfloor$ and $d(\tau)\le C\,d(R_b)$ if and only if $C<n/(n-1)$.
\end{enumerate}
In particular none of these pairs violates the Luo--Stevens conjecture in dimension $n$ with the depth condition
$d(\tau)\le\frac{n}{n-1}\,d(\sigma)$, nor with $d(\tau)\le\lceil d(\sigma)\rceil$.
\end{corollary}
\begin{proof}
(i) If $C\,d(R)<M$, Theorem~\ref{thmRank}(iii) applies; otherwise the character of Theorem~\ref{thmRank}(iv)
separates; and $C(M-1/n)<M$ if and only if $C<nM/(nM-1)$.  (ii) is Corollary~\ref{cor:sepC}, as
$2/(n-1)=\frac{n}{n-1}\,d(R_b)$.  Finally $nM/(nM-1)\le n/(n-1)$, and the separating twists have depth
$M=\lceil d(R)\rceil$ and $2/(n-1)\le1=\lceil d(R_b)\rceil$.
\end{proof}

Theorem~\ref{thmRank} shows that the twists of dimension at most $n-2$ and depth at most $d(\sigma)$ do not
determine $\sigma$.  This leaves the following question.

\begin{question}\label{q:nminus1}
Let $\sigma,\sigma'$ be irreducible $n$-dimensional representations of $W_F$ with $\det\sigma=\det\sigma'$, and
suppose that $\eps(s,\sigma\otimes\tau,\psi)=\eps(s,\sigma'\otimes\tau,\psi)$ for every irreducible
representation $\tau$ of $W_F$ with $\dim\tau\le n-1$ and $d(\tau)\le d(\sigma)$.  Is $\sigma\cong\sigma'$?
\end{question}

\bibliographystyle{amsalpha}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}